\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}

\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Rank-four approximation and restricted exactness for hypergraph matching marginals},
  pdfauthor={Yiheng Fang}
}
\providecommand{\the@dateline}{}
\newcommand{\R}{\mathbb R}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{plain}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{plain}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Rank-four approximation and restricted exactness\\
for hypergraph matching marginals}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
The F\"uredi--Kahn--Seymour conjecture asks whether every fractional
hypergraph matching can be rounded to a random matching with edge
marginals scaled by the factor $h_k=k/(k^2-k+1)$ for edges of size $k$.
We prove that for edge sizes at most four, one can attain all the
conjectured marginals multiplied by $198789/200000$ while retaining the
full singleton and pair marginals. Two further bounds attain the full
triple or full quadruple marginals, respectively, with a smaller
factor for the other size. We prove exactness when the positive
support has rank at most five and at most two nonsingleton sizes, and
when it has rank at most four and the graph formed by its pairs has
maximum degree at most four. Further incidence conditions give
exactness on supports with larger pair degrees. The proofs use local
quadratic inequalities for the approximation, transfers of fractional
capacity between edge sizes, and conditional rounding on the graph
remaining after larger edges have been sampled.
\end{abstract}

\vspace{4pt}

\section{Introduction}\label{sec:introduction}

The fractional matching polytope of a hypergraph imposes one
capacity constraint at each vertex. The matching polytope also
records the global restrictions on which edges can be chosen
together. A basic question is how much each coordinate of a fractional
matching must be scaled, as a function of the edge size, to enter the
matching polytope. Size-dependent scaling distinguishes the cost of
rounding a pair from that of rounding a larger edge, even when the
two are in the same fractional solution.

Throughout, $H=(V,E)$ is a finite hypergraph with distinct nonempty
edges. Its rank is the largest edge size, or zero if $E=\varnothing$.
A \emph{fractional matching} is a vector $x\in\R_{\ge0}^{E}$ with
\[
 X(v):=\sum_{e\ni v}x_e\le 1\qquad(v\in V).
\]
Write $E_i=\{e\in E:|e|=i\}$ and $E^+=\{e\in E:x_e>0\}$.
The matching polytope is the convex hull of the indicator vectors of
all pairwise disjoint edge families, including the empty family.
For a profile $g=(g_1,g_2,\ldots)$, a probability law on matchings
\emph{realizes $g$ for $x$} if $\Pr(e\in M)=g_{|e|}x_e$ for all $e$.
We write
\[
 h_k=\frac{k}{k^2-k+1},\qquad y_e=h_{|e|}x_e,
\]
and call a law realizing $h$ \emph{exact}.

F\"uredi, Kahn and Seymour~\cite{FKS} conjectured that $y$ lies in the
matching polytope for every fractional matching $x$. They proved
the weighted conjecture for uniform and for intersecting
hypergraphs, and for constant weights. The polytope formulation
amounts to a weighted guarantee. In one direction, an exact law
gives a matching whose weight under $w_e/h_{|e|}$ is at least
$\sum_e w_e x_e$. In the other direction, apply the weighted
guarantee to $w_e=h_{|e|}a_e$ for every $a\ge0$ and separate $y$
from the downward-closed matching polytope if necessary. Coordinate
thinning also turns marginal lower bounds into exact equalities.
See Anegg, Angelidakis and Zenklusen~\cite[Appendix A]{AAZ} for
the support-function formulation.

Bansal and Harris~\cite[Theorem 2.5]{BH} proved the conjecture in
rank three by iterated rounding. At rank four we obtain a common
factor on triples and quadruples while keeping the conjectured
pair marginal. We also give two choices that retain the
conjectured marginal at one of the two larger sizes.

\begin{theorem}[Rank-four profiles]\label{thm:profiles}
Let $H$ have rank at most four and let $x$ be a fractional matching.
For each row in the table there is a matching law with marginals
$g_{|e|}x_e$ for the displayed profile. Here $\tau=198789/200000$.
\[
\begin{array}{c|cccc}
 &g_1&g_2&g_3&g_4\\ \hline
 \text{I}&1&2/3&3\tau/7&4\tau/13\\[1pt]
 \text{II}&1&2/3&3/7&(16+\sqrt{87})/84\\[1pt]
 \text{III}&1&2/3&39/100&4/13
\end{array}
\]
\end{theorem}

For every nonnegative weight vector on a rank-at-most-four
hypergraph, row I gives a matching of weight at least
$\tau$ times the fractional optimum when edge $e$ is weighted by
$w_e/h_{|e|}$. The expectation before taking this common-factor
bound retains the full contribution from sizes one and two.
The rank-four profile of Bansal and Harris~\cite[Corollary 2.7(1)]{BH}
gives $(17/26,9/26,4/13)$ on sizes two to four.
Row III improves both the pair and triple coordinates at the same
quadruple coordinate. Row II reaches the exact triple coordinate,
and row I gives a common guarantee close to $h$ on both larger sizes.

Two mechanisms give exactness on support classes with arbitrarily
many edges. For two nonsingleton sizes, the extreme-point constraints
turn bounds on small-edge masses into a signed sum over large edges.
Capacity at a shared vertex allows the positive terms to be
absorbed by negative ones. In particular, this reaches the exact
discounts for size pairs $(3,4)$, $(3,5)$ and $(4,5)$, complementing
the bi-uniform bounds of Bansal and Harris~\cite[Section 3]{BH}.
In rank four, a different argument samples the larger edges first.
The closed neighborhoods of the pairs control their availability.
This lets us round pairs on tree and odd unicyclic components, and
gives exactness when the pair degrees are at most four.

The \emph{pair graph} has the $2$-edges as edges and their endpoints
as vertices. A star has a specified center whenever a choice is
needed, with either endpoint eligible in a one-edge component.
A \emph{bridge} consists of disjoint edges of sizes two and four
and a triple meeting both. A pattern such as $234$ consists of
three disjoint edges of the indicated sizes. Let $s_4$ be the
maximum size of a family of $4$-edges whose pairwise intersections
have size at most one, and let $\nu_4^*$ be the maximum total
fractional matching mass on the $4$-edge subhypergraph.

\begin{theorem}[Exactness on positive supports]\label{thm:exact}
Let $x$ be a fractional matching of $H$. Each of the following
conditions suffices for an exact law. All conditions refer to the
positive support $(V,E^+)$.
\begin{enumerate}
\item\label{it:sizes} The edge sizes belong to $\{1,2,4,5\}$, or
the rank is at most five and at most two nonsingleton sizes occur.
\item\label{it:counts} The rank is at most four, and at least one
of the following holds. There is no bridge. There are at most
$26$ edges. We have $s_4\le5$ or $\nu_4^*\le7/4$. If the pair graph
is bipartite, either $s_4\le11$ or $\nu_4^*\le18/5$ suffices.
\item\label{it:patterns} The rank is at most four, and either both
$224$ and $234$ are absent, or $234$ is absent and every component
of the pair graph is a star or a triangle.
\item\label{it:stars} The rank is at most four and the pair graph
consists of stars. Either there are at most three triples, or the
centers can be chosen so that in each star every matching of triples
avoiding its center covers at most four of its leaves. Under the
latter condition every exact law on the $3$- and $4$-edges extends.
\item\label{it:degree} The rank is at most four and the pair graph
has maximum degree at most four.
\end{enumerate}
\end{theorem}

A support of rank at most four and matching number at most two
satisfies condition~\ref{it:patterns}. In
condition~\ref{it:stars}, extension means that the projection to
sizes three and four retains the entire given law.

\begin{corollary}\label{cor:weighted}
For every nonnegative weight vector $w$ and every fractional
matching $x$ with a positive support as in
Theorem~\ref{thm:exact}, there is a matching $M$ with
\[
 \sum_{e\in M} (|e|-1+1/|e|) w_e \ \ge\ \sum_{e\in E} w_e x_e.
\]
In particular, the right-hand side can be the fractional optimum
whenever at least one optimal fractional matching has such a
positive support.
\end{corollary}

\begin{proof}
Under an exact law, the expectation of the left-hand side is
$\sum_e w_e x_e$. Some matching attains at least that expectation.
\end{proof}

We begin with deletion and extreme points. The rank-four profiles
follow from a vertex inequality and a quadratic sum over edges.
We then prove the two-size transfer and the residual rounding
statements. Repeated intersections and a bridge in a hypothetical
counterexample connect these arguments to the overlap and
forbidden-pattern conditions. We finish with the small-support
bound and an example that distinguishes selecting a larger-edge
law from extending a prescribed one.

\section{Deletion and tight incidence rows}\label{sec:deletion}

Let $0<g_k\le1$ for each relevant size. Define the discounted loads
\[
 P(v)=\sum_{e\ni v} g_{|e|}x_e,\qquad
 L_e=\sum_{f:f\cap e\ne\varnothing}g_{|f|}x_f.
\]
The closed load $L_e$ includes $e$. If a law realizes $g$ on the
deletion of $e$, then the probability that its sampled matching is
disjoint from $e$ is at least $1-L_e+g_{|e|}x_e$ by the union bound.
If $L_e\le1$, we can split off $g_{|e|}x_e$ of that probability
and add $e$ to those outcomes. In particular, a singleton $\{v\}$
can be inserted since $L_{\{v\}}=P(v)\le1$.
This is the deletion step of iterated rounding~\cite[Section 2]{BH}.

We call $x$ \emph{basic} if it is extreme in the fractional matching
polytope, and \emph{irreducible} for $g$ if $L_e>1$ for every
edge. In a class closed under deleting edges, a minimum-edge
counterexample has a positive basic irreducible fractional matching.
Indeed, the polytope is bounded since $0\le x_e\le1$ for each nonempty
edge. Any point is a convex combination of basic points. If all
basic points have the desired matching laws, mixing the laws gives
the same property for all points. A zero coordinate can be deleted,
and a coordinate with $L_e\le1$ can be handled by the insertion
step. The empty family has the deterministic empty law. All
existence hypotheses of Theorem~\ref{thm:exact} survive edge
deletion. A surviving substar can retain its original center.
For the assertion about a prescribed law in
condition~\ref{it:stars}, we will give a direct extension proof.

At a positive basic point, the incidence columns are independent
when restricted to rows $v$ with $X(v)=1$. Otherwise a nonzero
direction in the kernel would permit two sufficiently small
opposite perturbations, since all coordinates are positive and
all the remaining rows have slack. For any subfamily $D$, the
columns indexed by $D$ can have nonzero entries only at vertices
of $\bigcup D$. There must therefore be at least $|D|$ tight
vertices in $\bigcup D$. In particular
\begin{equation}\label{eq:surplus}
 \sum_{v\in\bigcup D}X(v)\ge |D|,
 \qquad S:=\sum_{e\in E}(|e|x_e-1)\ge0.
\end{equation}
Counting overlaps with $e$ at every common vertex and correcting
the self term gives
\begin{equation}\label{eq:closed-load}
 L_e\le \sum_{v\in e}P(v)-(|e|-1)g_{|e|}x_e.
\end{equation}
Each connected component of the pair graph is a tree or has
exactly one cycle, which must be odd. The independent incidence
columns bound its number of edges by its number of vertices,
and the alternating signed sum of the columns on an even cycle
would vanish.

\section{A vertex inequality for the common factor}\label{sec:common-factor}

Set $g=(1,p,q,r)=(1,2/3,3\tau/7,4\tau/13)$ and write $P=P(v)$ at a fixed vertex.

Suppose all $x_e>0$ and all $L_e>1$ on a nonempty extreme support. A singleton would
give $L_e=P(v)\le1$. Let $G$ consist of the 2-edges and their endpoints, and let
$m(v)=\deg_G(v)$, zero off $G$. Each component has at most as many edges as vertices by
independence of its incidence columns, hence $\sum_{m>0}(m-2)\le0$.

\paragraph{Constraints at the ends of 2-edges.} Every 2-edge mass $z$ satisfies
$1<p(2-z)$, hence $z<1/2$. At either end $P(v)>1-p+pz$, by bounding the remaining
neighborhood at the other end by $p(1-z)$. For a leaf edge of mass $z$ whose other end
carries 2-edge mass $T$, capacity bounds the mass of larger edges at the two ends by
$2-T-z$, giving $1<pT+(3/7)(2-T-z)$, so $5T-9z>3$. The neighbor must have degree at
least three, since otherwise $T\le z+1/2$. If a degree-three vertex has two leaf
neighbors, summing their inequalities gives $T+9w>6$ for its third mass $w<1/2$,
impossible. A degree-four vertex with four leaf neighbors would give $11T>12$ by
summation.

Two degree-two vertices cannot be adjacent. If their common edge has mass $z$ and the
other masses are $u_1,u_2$, the latter edges each give $1<p+pz+(3/7)(1-z-u_i)$. The
common edge gives $1<p(z+u_1+u_2)+(3/7)(2-2z-u_1-u_2)$. Together these imply
$(3+4z)/5<u_1+u_2<(4+10z)/9$, contrary to $z<1/2$.

\paragraph{Vertex inequality.} Write $m,n,l$ for the counts and $T,Y,Z$ for the masses
of sizes $2,3,4$ at a vertex. Put $c=1/10,\ U=1-(1-p)/q,\ d=1-c/U,\ K=(P-1+q)/q-c$, and
$z_+=\max(z,0)$. Define
\[
R_m=\begin{cases}
 (T-c)_+&m=1,\\
 -\min(dT,K_+)&m=3,\\
 -\min(dT,3K_+)&m=4,\\
 -dT&m\ge5,\\
 0&m=0,2 .
 \end{cases}
\]
Then $\sum_vR_m\le0$. Indeed a leaf of mass $z$ with neighbor $v$ has $1<P(v)+q(1-z)$,
so $z<U$ and $(z-c)_+\le\min(dz,K(v)_+)$. Sum at its neighbor using the leaf-count
bounds above.

Use the following exact rational coefficients.
\[
\begin{array}{r@{\,=\,}l@{\qquad}r@{\,=\,}l}
 u&1.76157556 &\lambda&0.335619623\\
 C_3&11.8254964 &\theta&-0.042376416\\
 C_4&12.1194763 &\xi&0.0914535775\\
 \multicolumn{2}{c@{\qquad}}{} &\eta&1.91757933
\end{array}
\]
Put $\sigma=1$ for $m\ge3$ and $-1$ otherwise, and
\[
J=\lambda(m-2)\mathbf1_{m>0}+\sigma(\theta T-\xi m)+\eta R_m .
\]
Then $\sum_vJ\le0$. The middle term cancels across every 2-edge incident to a vertex of
degree one or two. Each remaining 2-edge contributes $2(\theta z-\xi)\le0$ since
$0<z<1/2$ and $\xi\ge\max(0,\theta/2)$.

Give a size-$k$ edge of mass $z$ multiplier $w_2(z)=u,\ w_3(z)=C_3z,\ w_4(z)=C_4z$. At
each vertex define
\[
\Phi=\sum_{e\ni v}\left[\frac1k+w_k(x_e)\left(\frac{1+(k-1)g_kx_e}{k}-P(v)\right)\right],\qquad k=|e|\ \text{in each summand}.
\]
We prove $\Phi+J\ge\mathbf1_{X(v)=1}$. First take $T+Y+Z=1$. Replacing same-size masses
by their means can only decrease $\Phi$, since their quadratic coefficients are
nonnegative. Write
\[
\begin{aligned}
 F={}&\frac m2+\frac n3+\frac l4-1+u[m(1/2-P)+pT/2]\\
    &{}+C_3Y[(1+2qY/n)/3-P]+C_4Z[(1+3rZ/l)/4-P]+J.
\end{aligned}
\]
Terms with zero denominator are zero. Appendix~\ref{app:vertex} verifies $F\ge0$ by
exact rational arithmetic. At a slack vertex with $P<1/4$, $m=0,\ J=0$, and every
summand of $\Phi$ is positive. Otherwise fill the slack locally with one auxiliary
size-four incidence of mass $s=1-X(v)$. This increases $P$ to $P+rs$, decreases each old
summand, and can only decrease $J$. The added summand is $1/4+C_4s(1/4-P-rs/4)\le1/4$.
The filled row satisfies the same local 2-edge bound since $P$ increases while $T,m$
stay fixed. The tight-row calculation also permits this auxiliary incidence, since it
only uses the local bounds on the pair incidences and the totals at the filled row. It
gives $\Phi+J\ge3/4$ on the original row.

Finally $\sum_{v\in e}P(v)\ge L_e+(|e|-1)g_{|e|}x_e$ by counting intersections. All
multipliers are positive, so $\sum_v\Phi<|E|$. Summing the vertex inequality instead
gives $\sum_v\Phi\ge\#\{v:X(v)=1\}\ge |E|$. This contradiction completes the induction.

\section{Quadratic bounds and repeated intersections}\label{sec:quadratic}

For each of the profiles below, suppose all $L_e>1$ at a positive basic point. The tight
vertex rows of the incidence matrix have full column rank, since otherwise small
opposite perturbations preserve feasibility. Thus $S=\sum_e(|e|x_e-1)=\sum_v
X(v)-|E|\ge0$. For $C>0$, set
\[
Q_k(z)=1-[k+C(kg_k-1)]z+C(k-1)g_k z^2 .
\]
Writing $P(v)=\sum_{f\ni v}g_{|f|}x_f$, we have
\[
\sum_e x_e L_e\le\sum_v X(v)P(v)-\sum_e(|e|-1)g_{|e|}x_e^2
 \le\sum_e |e|g_{|e|}x_e-\sum_e(|e|-1)g_{|e|}x_e^2 .
\]
The first bound counts an intersecting pair once per common vertex and corrects the
diagonal exactly. For each unordered intersecting pair $e,f$, the excess in that bound
is $(|e\cap f|-1)(g_{|e|}+g_{|f|})x_ex_f$. Let $D$ be the sum of these excesses. Since
$\sum_e x_eL_e>\sum_e x_e$, this proves
\begin{equation}\label{eq:quadratic}
S+\sum_e Q_{|e|}(x_e)+CD<0.
\end{equation}

\subsection{Bounds on the pair components}\label{sec:component-shares}

Let $G$ have the 2-edges and their endpoints. Independence of the 2-edge incidence columns allows only tree or odd unicyclic components. Call vertices of degree $1,2,\ge3$ leaves, degree-two vertices and branch vertices. At the irreducible point, every leaf has a branch neighbor, no two degree-two vertices are adjacent, and every degree-two vertex meets a 3-edge. Each tree has at least five leaves and total branch excess $\sum_{\deg v\ge3}(\deg v-3)\ge2$. Here and below isolated vertices are omitted. Section~\ref{sec:pair-structure} proves these facts.

Each internal edge has two nonleaf endpoints. For each component write $l,d,b$ for the
three vertex counts and $t=1$ for a tree, $0$ otherwise. Group the two edges incident to
each degree-two vertex into one pair. The other internal edges are singles, numbering
$j=b-t-d$ by the edge count. Thus $d+j=b-t\le l$. In an odd unicyclic component $l\ge2$
and $j\ge1$, since a cycle without a branch-to-branch edge would alternate and have even
length.

At $g=h$ and $C=21/2$, we have $Q_2(z)=(1-2z)(1-7z/2)$ and
$Q_3(z)=(1-3z)^2$. Give each of a triple's vertices one third of
its $Q_3$. A leaf edge together with its leaf's share contributes
at least $a=23/162$. A group of two pairs together with its
degree-two vertex's share contributes at least $-b_0=-43/312$.
An ungrouped internal pair contributes at least $-c=-9/112$.

A leaf mass $z<2/9$ has incident 3-edge mass $Y>(7+84z)/33$, since
$(3/7)Y+(4/13)(1-z-Y)>1/3$. Up to $z=3/14$, $Q_2(z)\ge1/7$. Above it, $25/33<Y\le11/14$.
For $m\ge1$ incident 3-edges, the sum of their squares $Q_3$ is at least $(m-3Y)^2/m$ by
expanding around their mean. This expression is smallest over positive integers at
$m=2$, since $2<(3Y)^2<6$ and its forward difference is $1-(3Y)^2/[m(m+1)]$. The leaf
bound follows by minimizing
\[
Q_2(z)+(84z-15)^2/726
\]
at the right endpoint $2/9$ (its derivative there is negative and its second derivative
positive). For a pair with total mass $u$, one incident 3-edge has mass at most $1-u$.
Convexity gives the lower bound $2Q_2(u/2)+(3u-2)_+^2/3$, where $s_+=\max(s,0)$. Its
minimum is $-43/312$ at $u=19/26$. Minimizing $Q_2$ alone gives the single bound.

For this paragraph take $g=h$ and $C=21/2$. Consequently the component contributes at
least $al-b_0d-cj$. For a tree, the degree sum gives $b\le l-4$, hence this is at least
$(a-b_0)l+5b_0\ge5a$. For an odd unicyclic component it is at least $2(a-b_0)+(b_0-c)$.
Unallocated $Q_3$ shares are nonnegative.

\subsection{Structure of the pair graph}\label{sec:pair-structure}

The tight-row matrix has independent columns. The edges of a connected component of $G$
therefore number at most its vertices. Adding edges to a spanning tree shows it is a
tree or has one cycle. On an even cycle the alternating signed sum of the 2-edge columns
vanishes at every row, so such a cycle is impossible. Write $l,d,b$ for the numbers of
vertices of degrees $1,2,\ge3$ and $t=1$ for a tree or $0$ otherwise. The degree sum
gives
\[
l-b=2t+\sum_{\deg v\ge3}(\deg v-3).
\]

Write $p=2/3$, $q=g_3$, $r=g_4$, and $q_*=3/7$. These calculations apply to all profiles
used here, which satisfy $0<r<q\le q_*$ and $r\le4/13$. Every 2-edge of mass $z$ has
$1<L_e\le p(2-z)$, hence $z<1/2$. At a leaf of incident edge mass $z$, count that edge
at the other endpoint. If $Y$ is the leaf's total 3-edge mass, irreducibility gives
$qY+r(1-z-Y)>1-p=1/3$. In particular $Y>0$ and $z<1-1/(3q)$. If $T$ is the total 2-edge
mass at the opposite endpoint then also $1<pT+q_*(2-T-z)$, so $5T-9z>3$. A degree-one
neighbor would have $T=z$. A degree-two neighbor with other mass $w$ would have
$5w-4z>3$, impossible since $w<1/2$. Thus leaves attach to branch vertices.

At a degree-two vertex $v$ with incident masses $a,b$, the inequalities $1<P(v)+p(1-a)$
and $1<P(v)+p(1-b)$ give $P(v)>1-p+p(a+b)/2$. In the absence of a 3-edge there, $P(v)\le
p(a+b)+r(1-a-b)\le1/3+p(a+b)/2$, a contradiction. If two degree-two vertices were joined
by an edge of mass $z$, write $u,w$ for their other edge masses. Counting at the two
endpoints of each of these three edges gives
\[
\begin{gathered}
 1<p+pz+q_*(1-z-u),\qquad 1<p+pz+q_*(1-z-w),\\
 1<p(z+u+w)+q_*(2-2z-u-w).
\end{gathered}
\]
Their implications $(3+4z)/5<u+w<(4+10z)/9$ contradict $z<1/2$.

In a star with $l$ leaves, summing $5T-9z>3$ over its leaves yields $(5l-9)T>3l$. As
$T\le1$, $l\ge5$ and its center has excess $l-3\ge2$. In any other tree, take the
subtree induced by all nonleaves. It is connected because the path between any two
nonleaves has only nonleaves internally, and it has at least two vertices. At each of
its two or more ends, let $w$ be the mass of the unique 2-edge to a nonleaf. There must
be a leaf neighbor. With just one such neighbor the end has degree two, already
excluded. With exactly two, summing their inequalities gives $T+9w>6$, impossible since
$T\le1$ and $w<1/2$. Each end therefore has degree at least four. This gives branch
excess at least two and at least six leaves. In a unicyclic component at least two cycle
vertices are branch vertices, since the cycle has length at least three and degree-two
vertices cannot be adjacent. Hence $l\ge b\ge2$. At least one edge on the odd cycle
joins two branches, by parity.

\subsection{The two asymmetric profiles}\label{sec:asymmetric}

For $(g_3,g_4)=(3/7,(16+\sqrt{87})/84)$ and $C=21/2$, the formulas for $Q_2,Q_3$ and
their component bounds are unchanged. At leaves, the same lower bound on $Y$ applies
because replacing the discount on size four by $4/13$ only increases the possible
discounted load. The degree-two argument above still supplies a triple. The discriminant
of $Q_4$ is $((84g_4-16)^2-87)/4=0$, and its quadratic coefficient is positive. So
$Q_4\ge0$ and every summed component share is nonnegative, contradicting
\eqref{eq:quadratic}, including when the pair graph is empty.

For $(g_3,g_4)=(39/100,4/13)$, use $C=52/3$. Then $Q_4(z)=(1-4z)^2$,
$Q_2(z)=(1-2z)(1-52z/9)\ge-m$ on $[0,1]$ with $m=289/936$, and $Q_3(z)\ge 7z/5$ and
$Q_3(z)\ge1/3$ on that interval. At a leaf, $z<u=1-1/(3q)=17/117$ and its incident
triple mass exceeds
\[
Y_{\min}(z)=\frac{1/3-r+rz}{q-r}.
\]
The leaf-edge contribution plus its share of $Q_3$ is at least
$Q_2(z)+(7/15)Y_{\min}(z)$, a convex quadratic decreasing on $[0,u]$ with value
$4859/9477$ at $u$. Each pair at a degree-two vertex pays at most $2m-1/9=79/156$ in
deficit, since the vertex receives at least $1/9$ from an incident triple, and each
remaining single costs at most $m$. Both costs are below the leaf contribution. Since
$d+j\le l$, every component has nonnegative total contribution, unallocated shares and
$Q_4$ are nonnegative, and \eqref{eq:quadratic} is again impossible.

\subsection{Exactness from repeated intersections}\label{sec:overlap}

For size four,
\[
Q_4(z)=(1-4z)(1-63z/26)\ge -m_4,\qquad m_4=1681/26208 .
\]
Join two negative-$Q_4$ edges when they share at least two vertices. Each joined pair
contributes at least $2C(4/13)(1/4)^2=21/52>2m_4$ to $CD$. Take any maximal matching of
joined pairs. Any two unpaired negative edges meet in at most one vertex, since a
further pair could otherwise be added.
Thus the entire contribution of size four and $CD$ is bounded below by $-s_4m_4$.
Alternatively $Q_4(z)\ge-59z/300$ on $[0,1]$, by minimizing $Q_4(z)+59z/300$ there, so
the contribution is also bounded below by $-59\nu_4^*/300$.

For the exact cases under consideration, take a minimum-edge failure within the stated
class, which is closed under edge deletion. The residual pair argument in
Section~\ref{sec:residual-pairs} forces a vertex of degree at least five in every pair
component. For an odd unicyclic component the degree sum then gives $l-b\ge2$. Also
$b\ge2,\ j\ge1$, so $l\ge4$. Its surplus is at least
\[
al-b_0d-cj=(a-b_0)l+b_0(l-b)+(b_0-c)j\ \ge\ 4a-b_0-c.
\]
This exceeds both $5m_4$ and $(59/300)(7/4)$. The tree surplus $5a$ exceeds both $11m_4$
and $(59/300)(18/5)$. A bipartite pair graph here has only tree components. Thus each of
the stated bounds gives a nonnegative sum in \eqref{eq:quadratic}. An empty pair graph
is handled by Section~\ref{sec:two-sizes}. More generally, in a minimum-edge failure of
the unrestricted target with $t$ tree and $u$ odd unicyclic pair components,
\eqref{eq:quadratic} requires $s_4\ge11t+5u+1$.

\section{Transfer between two edge sizes}\label{sec:two-sizes}

Assume a positive basic irreducible support at profile $h$. Let $k\ge2$ be its smallest
size. Some vertex lies in $1\le j\le k$ size-$k$ edges, since their union has at least
as many vertices as edges and their total incidence count is $k|E_k|$. For each of those
edges count neighbors at that vertex first and use discount at most $p=h_k$ elsewhere.
With $A$ the total mass of those $j$ edges, averaging $1<P(v)+(k-1)p(1-x_e)$ gives
$p/k<P(v)-(k-1)pA/j$. If every larger discount is at most $p/k$, the right side is at
most $pA/k+(p/k)(1-A)=p/k$. This proves the single-size case and excludes size two in an
irreducible support with no triples. This is the size-gap argument of Bansal and
Harris~\cite[Theorem 2.6]{BH}.

For the remaining two-size cases, write $E_k,E_\ell$ for the edge
families, where $2\le k<\ell\le5$. For consecutive sizes, the
guarantee of Bansal and Harris~\cite[Theorem 3.4]{BH} gives
$g_\ell=3/10$ at $(k,\ell)=(3,4)$ and $g_\ell=4/17$ at $(4,5)$
when $g_k=h_k$. The transfer below establishes $g_\ell=h_\ell$
for these two cases and for $(3,5)$.

\paragraph{The two-size inequality.} Put $p=h_k$, $q=h_\ell$, $t=(p-q)/((k-1)p)$,
$b=(p-q)/((\ell-1)q)$. Write $U_k(v),U_\ell(v)$ for the masses at $v$ of sizes $k,\ell$,
$s(v)=1-X(v)=1-U_k(v)-U_\ell(v)$, and $j(v)$ for the number of $k$-edges at $v$.
Equation \eqref{eq:closed-load} and irreducibility give
\begin{equation}\label{eq:two-size-mass}
\begin{aligned}
 x_e&<\frac1k-t\sum_{v\in e}U_\ell(v)
       -\frac{\sum_{v\in e}s(v)}{k-1} &&(|e|=k),\\
 x_f&<\frac1\ell+b\sum_{v\in f}U_k(v)
       -\frac{\sum_{v\in f}s(v)}{\ell-1} &&(|f|=\ell).
\end{aligned}
\end{equation}
Let $W=\cup E_k$. Both $\sum_e(|e|x_e-1)$ and $\sum_{v\in W}X(v)-|E_k|$ are nonnegative.
Add the first to $\lambda\ge0$ times the second. Apply \eqref{eq:two-size-mass} to each
small-edge coordinate and collect the resulting terms in each large-edge coordinate. For
a large edge $f$, let $P$ be the sorted tuple of positive $j(v)$ on $f$, $m(P)$ its
length, and $n(P)$ its sum. The coefficient from $\sum_{v\in W}X(v)$ is $m(P)$, and
$\sum_{e\in E_k}\sum_{v\in e}U_\ell(v)=\sum_{f\in E_\ell}n(P)x_f$. The resulting
inequality is
\begin{equation}\label{eq:two-size-sum}
0<\sum_{f\in E_\ell}F_f,\qquad
F_f=C(P)x_f-1,\qquad C(P)=\ell+\lambda m(P)-(1+\lambda)kt\,n(P).
\end{equation}
Here $F_f<0$ for $P=\varnothing$ by \eqref{eq:two-size-mass}, and $F_f\le-1$ for
$n(P)>\ell/(kt)$ since $m(P)\le\ell$.

For a part $j$ at $v\in f$, with $z'=x_f$, upper bounds on $U_k(v)$ are $j(1/k-tz')$,
$1-z'$, and $K_j=j(1/k-t)/(1-jt)$ when $jt<1$. The first two follow from
\eqref{eq:two-size-mass} and capacity. For the third, each small edge through $v$ has
mass at most $1/k-t(1-U_k(v))$, since $1/(k-1)\ge t$ and $U_\ell(v)+s(v)=1-U_k(v)$. Sum
these bounds over the $j$ edges. For a pattern with $C(P)>0$, take the minimum $U(P)$ of
\[
\frac{1/\ell+b\sum_i A_i}{1-b\sum_i B_i}
\]
over all selections of one affine bound $A_i+B_i z'$ per part. The slopes are
nonpositive, so \eqref{eq:two-size-mass} gives $x_f<U(P)$ and $F_f<B(P):=C(P)U(P)-1$.
Only patterns with $B(P)>0$ can contribute positive terms.

\paragraph{Covering the positive terms.} Call a degree $j$ eligible if it appears in any
enumerated pattern with $B>0$. Write $r(P)$ for the number of eligible parts of a
pattern, counting multiplicity. For each eligible $j$, take minima or maxima over the
positive-bound patterns $P$ containing $j$, and use $A(P)=1/\ell+b\sum_{i\in P}K_i$ for
these patterns. The finite calculation in Appendix~\ref{app:transfer} confirms that
each required $K_i$ exists. Define
\[
\begin{aligned}
L&=\max\{0,\min_P[K_j+(1/C(P)-A(P))/b]\},\qquad T=\min_P 1/C(P),\\
U&=\max_P U(P),\qquad D=\max_P B(P),\qquad R=(\ell-1)\max_P[A(P)-1/C(P)].
\end{aligned}
\]
If there are $d\ge1$ positive terms incident to $v$ of degree $j$ in the $k$-edge
family, then $U_k(v)\ge L$, $s(v)\le R$, and their masses lie in $[T,U]$. These bounds
follow by substituting $x_f>1/C(P)$ and the constants $K_i$ into
\eqref{eq:two-size-mass}, using $U_k(v)$ in place of $K_j$ for the lower load bound.
Capacity implies $d\le\lfloor(1-L)/T\rfloor$.

For each such $j,d$, the finite calculation gives $\ell dD<1$. Suppose no incident edge
has $F_f\le-r(P)dD$. Every nonpositive term at the vertex then has $C(P)>0$ and is in
the finite pattern range of \eqref{eq:two-size-sum}. Its pattern satisfies
$B(P)>-r(P)dD$, and its mass is at least $(1-r(P)dD)/C(P)>0$. Let $J$ be the minimum of
these mass lower bounds over enumerated patterns containing $j$ satisfying that strict
test, and $Z$ the maximum of their $U(P)$. The number of nonpositive terms is at most
$\lfloor(1-L-dT)/J\rfloor$. The finite calculation in Appendix~\ref{app:transfer} gives
\begin{equation}\label{eq:capacity-test}
K_j+R+dU+\left\lfloor(1-L-dT)/J\right\rfloor Z<1.
\end{equation}
The last term is zero when the set of tested patterns is empty. This upper bound
contradicts $U_k(v)+U_\ell(v)+s(v)=1$, so there is an incident edge with
$F_f\le-r(P)dD$. Assign each positive term to one of its eligible vertices. At a vertex
with assigned terms, their total is at most $dD$. Transfer that total to one such
incident negative term. A negative term can receive transfers from at most $r(P)$
vertices, each of size at most $-F_f/r(P)$. Hence the total of \eqref{eq:two-size-sum}
is nonpositive, a contradiction.

For the size list $\{1,2,4,5\}$, remove singletons by deletion. An irreducible point
cannot contain pairs by the size-gap bound, so the $(4,5)$ case completes the proof
of condition~\ref{it:sizes} in Theorem~\ref{thm:exact}.

\section{Rounding on the residual pair graph}\label{sec:residual-pairs}

We prove a componentwise extension lemma.

\begin{lemma}[Residual pair rounding]\label{lem:residual}
Suppose $x$ is positive, basic and irreducible for $h$ in rank at most
four, and let $C$ be a component of the pair graph. Fix an exact law
on the deletion of the pairs of $C$. For $d\in E(C)$ let $A_d$ be its
availability probability under that law. If at every vertex $v$ of
$C$ one has
\[
\sum_{d\in E(C):\,v\in d}\frac{(2/3)x_d}{A_d}\le 1,
\]
then the law extends to an exact law including the pairs of $C$.
Each $A_d$ is positive. The row bound holds at a vertex of degree
at most four, and at a vertex of degree $m\ge5$ whose total pair
mass is at most $3m/(5m-9)$.
\end{lemma}

\begin{proof}
Fix $C$ and the law on its deletion. For $d=\{v,w\}$ in $C$, write $T_v=\sum_{d'\ni v,\
|d'|=2}x_{d'}$, and define $A_d=\Pr(d\text{ is disjoint from the sampled matching})$.
The pairs in other components cannot block $d$. Put $p=2/3,\ q=3/7$. Counting pair
neighbors exactly and bounding the other neighbors by vertex capacities gives
\[
1<L_d\le 2q+(p-q)(T_v+T_w)-p x_d,\qquad
A_d\ge1-q(2-T_v-T_w)>\tfrac25+\tfrac65 x_d .
\]
In each outcome keep only available pairs of $C$ and prescribe conditional marginal
$\alpha_d=p x_d/A_d$ for each of them. With $F(z)=pz/(2/5+6z/5)$, we have
$\alpha_d<F(x_d)$, and $F$ is increasing and concave on $[0,1]$ by differentiation. At a
vertex of degree $m$ in $C$, the sum of the conditional marginals is at most $mF(T_v/m)$
by concavity applied to all incident pair masses. This is at most $20/21$ if $1\le
m\le4$, using $T_v\le1$. For $m\ge5$ it is at most one if $T_v\le3m/(5m-9)$. On any two
adjacent cycle edges the sum is at most $2F(1/2)=2/3$.

Suppose the row bound is at most one everywhere in $C$. Each residual component is a
tree or has one odd cycle. On a cycle, $3\alpha/2$ is a feasible pair fractional
matching by the two-edge bound, so Section~\ref{sec:two-sizes} gives a cycle matching
with marginals $\alpha$. Root the branches at cycle vertices, or at an arbitrary root in
a tree. Process away from the roots. If the current vertex is free from sampled residual
pairs, choose at most one child edge. Use conditional probability equal to each child
edge's desired marginal divided by the probability that the vertex is free. Their sum is
at most one because the already considered incident edges are mutually exclusive and
have their prescribed marginals. A vertex free with probability zero has zero child
demand. No previously sampled residual pair meets a child vertex. Averaging this
extension over the initial law gives $A_d\alpha_d=p x_d$ for every pair of $C$.
\end{proof}

In a minimum-edge failure of condition~\ref{it:degree} of Theorem~\ref{thm:exact}, the
deletion of $C$ has an exact law and every vertex of $C$ meets the row bound, a
contradiction. If there are no pairs, Section~\ref{sec:two-sizes} already applies. Also,
in an edge-minimum failure of the unrestricted target, every pair component must contain
a vertex of degree $m\ge5$ with $T_v>3m/(5m-9)$. Otherwise the same extension applies to
that component.

\subsection{Odd unicyclic components with at most nine pairs}\label{sec:short-components}

A cycle of length at least five can have only direct leaf attachments at this size,
because an off-cycle nonleaf would require at least five off-cycle vertices, from three
leaf children, their parent and the second attachment. A cycle of length at least five
has at least three attachment vertices and at most four leaves, so the maximum degree is
at most four. We can therefore restrict to a triangle with at most six off-cycle
vertices and at least two attachment vertices.

We refine the residual row bound above for this last graph. At a vertex with pair load
$T\le1$, take a group of neighbors all having pair load at least $c$. Write $z$ for the
total mass to these neighbors, $j\ge1$ for the number of remaining neighbors, and
$b_T=1-2q+qT$. Using $A_d\ge b_T+qT_w$ for the other endpoint $w$, and $T_w\ge x_d$ for
every pair, gives the upper bound
\[
R_{j,c}(T,z)=p\left(\frac{z}{b_T+qc}+\frac{T-z}{b_T+q(T-z)/j}\right).
\]
The second term uses concavity in the individual masses to average the $j$ remaining
edges. For $c\ge1/j$, $R_{j,c}(T,z)\le R_{j,c}(1,z)$. In fact the derivative in $T$,
divided by $p$, is
\[
\frac{1-2q+qz}{(b_T+q(T-z)/j)^2}-\frac{qz}{(b_T+qc)^2}\ \ge\ 0.
\]
For $c=3/5$ and $j=4,5,6$, $R_{j,c}(1,z)$ decreases in $z$. The derivative divided by
$p$ is $1/(b_1+qc)-b_1/(b_1+q(1-z)/j)^2$, largest at $z=0$. Its sign there is
nonpositive since $2/j+3/(4j^2)\le3/5$. We also use $R_{4,16/45}(1,z)<1$ on $0\le
z\le1$. With $a_*=b_1+q(16/45)=76/105$, multiplying positive denominators reduces this
inequality to $6z^2+(47a_*-38)z+a_*>0$, whose discriminant is negative.

Let the triangle vertices be $v,w,b$, with pair masses $d=x_{vw},g=x_{vb},h=x_{wb}$. If
$w$ has exactly one pendant leaf edge of mass $u$ and $b$ has no attachment, the leaf
inequality gives $T_w<(9(d+h)-3)/4$. Applying the pair bound $5(T_w+T_b)-14h>3$ from the
first displayed load inequality above to $wb$ and using $T_b=g+h$ yields
$45d+9h+20g>27$. Since $g,h<1/2$, this implies $d>5/18$ and $d+g>1/2$.

If all attachments are direct leaves, a degree-five vertex is adjacent to another
attachment vertex with pair load above $3/5$. Its row is at most $R_{4,3/5}(1,0)=56/57$.
A vertex $v$ of degree six or seven has four or five leaves. There are three
possibilities for the other attachments.

\begin{itemize}
\item Only $w$ has a leaf and it has exactly one. Use $d>5/18$ and $c=3/5$, with $j=5$
or $6$ according to the degree. Both $R_{5,3/5}(1,5/18)=14635/14877$ and
$R_{6,3/5}(1,5/18)=122479/122931$ are less than one.

\item Both $w,b$ have leaves. Then $v$ has degree six, and both neighbors have load
above $3/5$. Use $j=4,c=3/5$.

\item Only $w$ has leaves and it has two. Then $v$ has degree six. The sum of the two
leaf inequalities gives $10T_w-9(T_w-d-h)>6$, hence $d+h>(6-T_w)/9\ge5/9$. For $d\ge1/5$
use the neighbor $w$ and $R_{5,3/5}(1,1/5)=173/174$. For $d<1/5$ we have $T_b\ge
h>16/45$. Use both $w,b$ and $R_{4,16/45}(1,d+g)<1$.
\end{itemize}

If an off-cycle nonleaf occurs, every cycle vertex has degree at most four. A
degree-five cycle vertex would supply three distinct off-cycle children, and one of the
attached trees has at least four vertices from an off-cycle nonleaf and its three
descendant leaves. Counting this tree, the other required children, and the second
attachment uses at least seven off-cycle vertices. An off-cycle vertex of degree at
least five must use at least five vertices in its descendant tree, including itself and
four children. The second attachment uses another vertex. Thus the only such case has an
off-cycle vertex of degree five with four leaf children adjacent to $v$, and one leaf
adjacent to $w$, with $b$ unattached. By the triangle inequality just proved, $T_v\ge
d+g>1/2$. The row at the off-cycle degree-five vertex is bounded using $j=4,c=16/45$.

All residual rows now have sum at most one, and the two-edge cycle bound above still
holds. Applying residual rounding to the exact law on the proper deletion of the pair
component contradicts failure.

\section{A bridge in an irreducible support}\label{sec:bridge}

The next argument proves the no-bridge case and supplies the
configuration used for the forbidden-pattern and small-support
bounds. In a positive basic irreducible support containing all
three sizes, we will find a $4$-edge with positive contribution
to the sum in \eqref{eq:bridge-surplus} that avoids the pair graph
and meets a triple incident with a pair.
Work with $g=h$ and assume a nonempty positive basic irreducible support of rank at most
four. If any one of sizes $2,3,4$ is absent, Section~\ref{sec:two-sizes} already
applies. Write $p=2/3,\ q=3/7,\ r=4/13$, $X_i(v)=\sum_{e\ni v,\,|e|=i}x_e$, and
$n_i(v)=|\{e\ni v:|e|=i\}|$. Put $H_i(e)=\sum_{v\in e}X_i(v)$, $N_i(e)=\sum_{v\in
e}n_i(v)$ and $s_e=\sum_{v\in e}(1-X(v))$. In \eqref{eq:closed-load}, write
$P(v)=h_kX(v)+\sum_i(h_i-h_k)X_i(v)$ at vertices of a size-$k$ edge. For
$k=2,3,4$, solving for the mass of the edge gives
\begin{equation}\label{eq:bridge-mass}
\begin{aligned}
2x_d-1&<-\tfrac57 H_3(d)-\tfrac{14}{13}H_4(d)-2s_d,\\
x_e&<\tfrac13+AH_2(e)-tH_4(e)-s_e/2,\\
x_f&<\tfrac14+B_2H_2(f)+B_3H_3(f)-s_f/3,
\end{aligned}
\end{equation}
where $A=5/18,\ t=11/78,\ B_2=7/18,\ B_3=11/84$. Count a leaf's 2-edge at its other
endpoint. This gives $qX_3(v)+rX_4(v)>1/3$ at the leaf. In particular
$X_2(v)<2/9-(11/39)X_4(v)$ by $X_3(v)\le1-X_2(v)-X_4(v)$.

For size-three $e$ define $\gamma_e=11/26$ when $N_2(e)=0$ and $\gamma_e=G=297/832$
otherwise. We first show
\begin{equation}\label{eq:triple-charge}
(3-\tfrac57 N_2(e))x_e-1<-\gamma_e H_4(e).
\end{equation}
When $N_2(e)=0$, multiply its bound in \eqref{eq:bridge-mass} by three. When $N_2(e)=1$,
its single 2-edge incidence is at a leaf of the 2-edge graph, so $H_2(e)<2/9$. Equation
\eqref{eq:bridge-mass} gives $tH_4(e)<32/81-x_e$. Multiply by $81/32=G/t>16/7$ to obtain
\eqref{eq:triple-charge}. For $N_2(e)\ge2$, substitute $H_2(e)+H_4(e)\le3(1-x_e)$ into
\eqref{eq:bridge-mass} to obtain
\[
\tfrac{14}{39}H_4(e)<1-\tfrac{11}{7}x_e.
\]
Because $3-\tfrac57N_2(e)\le11/7$ and $14/39>G$, \eqref{eq:triple-charge} follows.

Sum the first line of \eqref{eq:bridge-mass} over all $2$-edges.
This assigns the term $-\tfrac57 N_2(e)x_e$ to each triple $e$.
Combine this with the triple's contribution to $S$ and apply
\eqref{eq:triple-charge}. Counting intersections by their common
vertices then gives
\begin{equation}\label{eq:bridge-surplus}
0\le S<\sum_{|f|=4}F_f,\qquad
F_f=\left(4-\tfrac{14}{13}N_2(f)-\sum_{|e|=3}|e\cap f|\gamma_e\right)x_f-1.
\end{equation}
The strict inequality follows from at least one bound on a 2-edge or 3-edge. The sums
count shared vertices with multiplicity.

For a 4-edge $f$ with $a=N_2(f)\ge1$, set $b=N_3(f)$, $z=x_f$, and $D=B_2-B_3$. Its
coefficient in \eqref{eq:bridge-surplus} is at most $C=4-14a/13-b/3$. If $a\ge3$, then
$C\le10/13$, and $z\le1$ suffices. If $a\in\{1,2\}$ then $b\ge1$. Otherwise a vertex
$v\in f$ with $m\in\{1,2\}$ incident 2-edges sees no 3-edge. For each 2-edge $d$ at $v$,
irreducibility gives $1<P(v)+p(1-x_d)$. Average this to get
\[
p/2<P(v)-pX_2(v)/m
\le p(1-1/m)X_2(v)+r(1-X_2(v))\le p/2.
\]
For $a=2$, each 2-edge incidence in $f$ contributes mass less than $1/2-7z/13$ by
\eqref{eq:bridge-mass}. Feasibility gives $H_2(f)+H_3(f)\le4(1-z)$. The size-four bound
then gives
\[
z<\frac{1/4+4B_3+D}{1+4B_3+14D/13}=130/227.
\]
The product with $C\le59/39$ is below one if $C>0$. If $a=1$, its lone 2-edge vertex $v$
is a leaf. Using $H_2(f)<2/9$ and the same feasibility bound gives
\[
z<\frac{1/4+4B_3+2D/9}{1+4B_3}=1885/3456.
\]
The product with $C\le62/39$ is below one for $b\ge4$ and $C>0$. For $a=1$ and $1\le
b\le3$, every 3-edge incident outside $v$ has $H_2(e)\le2(1-x_e)$ and $H_4(e)\ge z$,
hence $x_e<4/7-(33/364)z$. There are at most $b-1$ such incidences because $v$ has a
3-edge. At $v$ use $X_2(v)+X_3(v)\le1-z$ and the leaf bound. Equation
\eqref{eq:bridge-mass} yields
\[
z<1/4+B_3(1-z)+D(2/9-11z/39)+(b-1)B_3(4/7-33z/364).
\]
The right side decreases in $z$, and is below $1/C$ when evaluated at $1/C$, as checked
for $b=1,2,3$. This proves $F_f\le0$ whenever $a\ge1$.

Now take a 4-edge $f$ avoiding the 2-edge graph and whose 3-neighbors also avoid that
graph. Its coefficient in \eqref{eq:bridge-surplus} is $4-an$, with $a=11/26$ and
$n=N_3(f)$. If $n=0$, \eqref{eq:bridge-mass} gives $F_f<0$. If $F_f>0$ and $n>0$, then
$z>1/(4-an)$ and
\[
H_3(f)>(a/(4B_3))nz=(21/26)nz.
\]
Indeed $4z-anz>1$ and $z<1/4+B_3H_3(f)$. Each of the $n$ masses in $H_3(f)$ is below
$1/3-tz$ by \eqref{eq:bridge-mass}. Comparison gives $z<13/37$, so $n<30/11$. At a
vertex of $f$ with exactly one incident 3-edge, \eqref{eq:bridge-mass} bounds the same
mass by $1/3-t(1-X_3(v))$, since $X_4(v)+1-X(v)=1-X_3(v)$ and $1/2\ge t$. Solving gives
$X_3(v)<15/67<(21/26)(26/93)$. Because $z>26/93=1/(4-a)$, at least one vertex must have
two or more 3-incidences. Thus $n=2$, both incidences at one vertex $v$.

At that vertex, sum the bounds $x_e<1/3-t(1-X_3(v))$ for the two 3-edges and solve. With
the 4-edge bound this gives $21/41<X_3(v)<15/28$ and $13/41<z<251/784$. Consequently
$F_f<99/10192$. If $f$ were the sole 4-edge at $v$, the slack there would exceed
$1-15/28-251/784$. Reinstating one third of this slack in \eqref{eq:bridge-mass} would
give $z<13/41$. There is therefore another 4-edge $f'$ at $v$. Its mass is less than
$7/41$ by capacity, and its coefficient in \eqref{eq:bridge-surplus} is at most $41/13$
since the same two triples contribute charge $a$ there. Thus $F_{f'}<-6/13$. Two
positive edges cannot be assigned to the same $v$ since $2(13/41)+21/41>1$. Each
auxiliary edge can be used at most four times, and $4(99/10192)<6/13$. Charge each
positive term of this type to one such auxiliary edge.

The strict positive sum \eqref{eq:bridge-surplus} therefore forces a positive term on a
4-edge that avoids all 2-edges and meets a 3-edge that meets a 2-edge. This is an outer
edge of a bridge. In particular if $f$ has $k$ distinct 3-neighbors, its mass satisfies
\begin{equation}\label{eq:bridge-window}
\frac{1}{4-kG}<x_f<\frac{65}{128}.
\end{equation}
For the lower bound use \eqref{eq:bridge-surplus}, where each of the $k$ neighbors
contributes at least $G$. The same argument excludes every case with no bridge, because
there is then no positive term left after charging. For the upper bound use
\eqref{eq:bridge-mass} with $H_2(f)=0$ and $H_3(f)\le4(1-x_f)$. The bounds also imply
$N_3(f)\le5$, since $N_3(f)<(4-128/65)/G<6$.

\section{Exact extensions on stars}\label{sec:stars}

Put $(p,q,r)=(2/3,3/7,4/13)$ and omit singletons until the larger edges and pairs have
been sampled.

\subsection{Spoke insertion}\label{sec:spoke-insertion}

Fix a star in the pair graph, its center $c$, and a probability law on matchings of the
3- and 4-edges with exact marginals. The input law may also include 2-edges in other
components, which have no vertices in this star. For each leaf $v$ write
$u_v=x_{\{c,v\}}$, and let $T$ be the sum over all leaves. For a nonempty leaf set $S$,
put $s=|S|$, $t=\sum_{v\in S}u_v$, $u_*=\max_{v\in S}u_v$, and
\[
C_c=\sum_{\substack{e\ni c\\|e|\in\{3,4\}}}y_e,\qquad
I(S)=\sum_{\substack{|e|=3\\c\notin e}}|e\cap S|x_e .
\]
Let $m(S)$ be the maximum number of leaves of $S$ covered by a matching of triples
avoiding $c$. Suppose that for every such $S$ there is a choice of
$B(S)$ below for which $C_c+pt+B(S)\le1$.
\begin{equation}\label{eq:availability}
B(S)\in\left\{
  q(1-u_*),\
  \frac{s-t}{m(S)/q+(s-m(S))/r},\
  \frac{r(s-t)+(q-r)I(S)}s
\right\}.
\end{equation}
Then the law extends to the exact marginals on this star. To see the probability bounds,
let $A_S$ be the event of a free center with all of $S$ occupied. The marginal occupancy
of a leaf of spoke mass $u_*$ gives the first bound on $\Pr(A_S)$. For the second bound
charge each occupied leaf $1/h_{|e|}$ when its covering edge is $e$. The expected cost
is at most $s-t$ by capacity and the exact marginals. On $A_S$, at most $m(S)$ leaves
are covered by triples, so the denominator is a lower bound on this cost. For the third
bound, count occupied leaves on center-free outcomes. The expected count is at most
$r(s-t)+(q-r)I(S)$, by applying discount $r$ to all larger mass at the leaves and the
premium $q-r$ to center-free triples. The count equals $s$ on $A_S$. Since edges through
the center are mutually exclusive, the probability of some available spoke in $S$ is
$1-C_c-\Pr(A_S)\ge pt$.

For completeness, let $K$ be the compact convex set of spoke marginal vectors attainable
by deciding, separately for each sampled outcome of the given law, whether to add no
spoke or one available spoke. Splitting outcome mass gives convexity and dropping chosen
spokes gives coordinatewise downward closure among nonnegative vectors. If a nonnegative
target $z$ lies outside $K$, a closest point $b$ of $K$ satisfies $b\le z$, since
trimming an excessive coordinate would decrease the distance. Differentiating the
squared distance along segments from $b$ to $b'\in K$ gives $(z-b)\cdot b'\le(z-b)\cdot
b<(z-b)\cdot z$. Hence it suffices to achieve the target expected weight for each
nonnegative weight vector. For a vector of spoke weights, insert a heaviest available
spoke, and use weight zero when none is available. For each strictly positive threshold
the leaves whose weights reach the threshold form $S$, and the subset availability bound
implies that the probability of reaching this threshold is at least the sum of target
spoke marginals in $S$. Integration over the thresholds, equivalently a finite sum over
intervals between consecutive weights, proves the desired weighted bound. This
establishes the extension. Different star components can make the resulting conditional
choices independently because their vertex sets are disjoint.

For $s\le4$ use the first bound, $C_c\le q(1-T)\le q(1-t)$, and $u_*\ge t/s$. The
maximum over $0\le t\le1$ is at most $\max(2q,p+3q/4)=83/84$. For $s\ge5$ and
$m(S)\le4$, the second denominator $K_0$ is at least $4/q+(s-4)/r$. This lower bound is
at least both $s/(1-q)$ and $3(s-1)$, as seen at $s=5$ and from the affine slopes. These
are the endpoint tests at $t=0,1$ for $q(1-t)+pt+(s-t)/K_0\le1$. With the third bound
and $C_c\le q(1-t)$, the expression is increasing in $t$ for $s\ge5$, since $p-q-r/s>0$.
Its value at $t=1$ is at most one if $I(S)\le(7s+84)/33$. This proves the mass test for
$s\ge5$ and condition~\ref{it:stars} under the four-leaf coverage hypothesis. An exact
law on sizes three and four exists by the two-size result. Singletons can be inserted
afterwards by the common deletion test, since $g_j\le1$.

\subsection{Forbidden disjoint configurations}\label{sec:patterns}

The hypotheses in condition~\ref{it:patterns} of Theorem~\ref{thm:exact} survive edge
deletion. In an edge-minimal failure, remove zeros and take a positive basic irreducible
point as in Section~\ref{sec:deletion}. By Section~\ref{sec:bridge}, there is a 4-edge
$f$ with positive residual, disjoint from the pair graph, and a bridge with outer 4-edge
$f$. Any two disjoint pairs would form $224$ together with this witness $f$. Therefore
under the first hypothesis the pairs are mutually intersecting. A family of distinct
mutually intersecting 2-edges is a star or triangle. If the pairs $ij,ik$ have a third
edge avoiding $i$, it must be $jk$, and every pair meeting all three is one of these
three. Under the second hypothesis the star-or-triangle condition is given.

A triangle component cannot occur in an irreducible support. If its three masses sum to
$T_\Delta\le3/2$ by the three vertex capacities, a pair of mass $u$ has $L_e\le
pT_\Delta+q(2-T_\Delta-u)$. The average of these bounds is $2q+(p-4q/3)T_\Delta\le1$.
For a star with $l$ leaves and total spoke mass $T\le1$, the same bound follows for each
spoke by counting all pairs at the center and counting larger edges at either endpoint
using $q$. Irreducibility gives $5T-9u>3$ for each spoke. Summing yields $l\ge5$. The
bridge ensures at least one star. When $234$ is absent, every triple avoiding its center
meets $f$. Indeed a triple avoiding $f$ and the center misses some leaf of a star with
at least five leaves, producing a $234$ matching with that spoke and $f$.

We bound the leaf incidence mass of triples meeting $f$. Use the constants $A=5/18,\
t_0=11/78,\ B_3=11/84$ and the own-mass inequalities in \eqref{eq:bridge-mass}. Write
$z=x_f$, and let $k$ be the number of distinct triple neighbors of $f$. Its positive
residual and the fact that each triple charge is at least $1/3$ give $z>1/(4-k/3)$,
while $z<65/128$ by capacity and the own-mass bound. Thus $k\le6$. The case $k=0$
contributes zero.

Each neighbor triple contains at most two leaves. If it meets two, the third vertex is
in $f$, outside the pair graph, and its 2-edge incidence mass is below $4/9$ by the leaf
bound. Its mass is then below $37/81-t_0z$. If it meets one, its total incidence mass of
pairs is at most twice one minus its own mass, because one vertex is in $f$. Its
own-mass bound gives at most $4/7$. Since $4/7<2(37/81-t_0(65/128))$, a triple
contributes at most $2(37/81-t_0z)$ leaf incidence mass in either case. Assign each
triple to one common vertex of $f$. A group of $j$ contributes at most
$\min\{2j(37/81-t_0z),2(1-z)\}$, with the second bound from capacity at the assigned
vertex. This upper bound decreases weakly as $z$ increases. Substitute $z=1/(4-k/3)$ and
take the maximum over ordered nonnegative integer quadruples of sum $k$, for
$k=1,\ldots,6$. The 209 quadruples give the successive maxima
$881/1053,8729/5265,863/351,6805/2106,8651/2457,3733/1053$. Each is below $119/33$. Thus
$I(S)<119/33\le(7s+84)/33$ for every $s\ge5$. Delete the spokes of one star, take an
exact law on the proper deletion by minimality, then apply \eqref{eq:availability} to
insert the spokes. This contradicts failure.

\subsection{At most three triples}\label{sec:three-triples}

Assume a positive basic irreducible support with a star forest as its pair graph. Write
$X_i(v)$ for the size-$i$ load at $v$.

Fix a component with $\ell$ leaves and 2-edge mass $T$. At a leaf $v$, let $u_v$ denote
its 2-edge mass. Counting all edges through the center, then the remaining edges at the
leaf, gives
\[
1<L_d\le pT+q(1-T)+qX_3(v)+rX_4(v)
\le pT+q(2-T-u_v).
\]
Thus $u_v<(5T-3)/9$. Summing gives $(5\ell-9)T>3\ell$, which with $T\le1$ implies
$\ell\ge5$ and $T>3/5$. The argument also applies to an isolated 2-edge treated as a
star with a designated center. Each leaf has $X_3(v)>0$, since the discounted center
load is at most $p$ and the size-four contribution at the leaf is at most $r<1-p$.

Every 3-edge $g$ has $x_g<14/27$. If $g$ meets a center, the center's 2-edge mass
exceeds $3/5$, so $x_g<2/5$. Otherwise each vertex of $g$ sees 2-edge mass less than
$2/9$ or zero. The rank-four inequality $x_g<1/3+(5/18)\sum_{v\in g}X_2(v)$ gives
$x_g<1/3+(5/18)(2/3)=14/27$. Singletons are absent because their closed loads are at
most one.

Suppose a leaf $v$ has just one 3-edge. Then $X_3(v)<14/27$ and $X_4(v)\le1-u_v-X_3(v)$.
In the first neighborhood bound, substitution and division by $r>0$ give
\[
u_v<\frac{13}{108}-\frac{65}{84}(1-T).
\]
For every other leaf retain $u_v<(5T-3)/9=2/9-(5/9)(1-T)$. Write $D$ for the number of
incidences of 3-edges with leaves of the component and $s$ for the number of leaves
having exactly one. Every leaf has at least one, so $s\ge2\ell-D$. Adding the bounds
gives
\[
1+\left(s\frac{65}{84}+(\ell-s)\frac59-1\right)(1-T)
<\frac{2\ell}{9}-\frac{11s}{108}.
\]
The left side is at least one since $\ell\ge5$. If $D\le8$, then $5\le\ell\le8$ and the
right side is at most $(2\ell+88)/108\le104/108$. This contradiction proves $D\ge9$ for
each star.

In a positive basic irreducible point Section~\ref{sec:bridge} supplies a bridge whose
4-edge avoids the entire 2-edge graph. The middle 3-edge uses at least one vertex
outside that graph, so it contributes at most two leaf incidences in total. If there are
at most three 3-edges, their total number of leaf incidences is at most $2+3+3=8$,
contradicting the existence of a star from the bridge. The class with at most three
3-edges and a 2-edge graph consisting of stars is closed under edge deletion. The
deletion argument therefore proves the exact marginal theorem for this class with no
support-size cap.

\subsection{Optimizing the larger-edge law}\label{sec:residual-optimization}

For a given law on larger edges, the pair marginals can also be
tested by maximizing the weight of a residual matching. Allowing
the larger-edge law itself to vary gives the following criterion.
Given any fractional matching with edge sizes in $\{2,3,4\}$, let $\mathcal D$ be the
nonempty compact set of exact laws on the larger edges. For a larger matching $N$, let
$G_N$ consist of the pairs disjoint from $N$, and let $\nu_a(G_N)$ be the largest total
$a$-weight of its matchings. An exact full law projects to a law in $\mathcal D$ and its
conditional pair weight is bounded by $\nu_a(G_N)$. The converse follows if
\begin{equation}\label{eq:residual-weights}
\forall a\in\mathbb R_{\ge0}^{E_2}\quad
\max_{\mu\in\mathcal D}\mathbb E_{N\sim\mu}\nu_a(G_N)\ \ge\ \sum_{|e|=2}a_e y_e .
\end{equation}
For any nonnegative weights on all edges, use their pair part as $a$, sample from a
maximizing $\mu$, and add a maximum-weight residual matching. The expected larger-edge
weight equals its target. Apply the closest-point argument above to the compact
downward-closed convex hull of full matching indicators, as in the marginal formulation
of the conjecture. This gives an exact full law. Singletons can then be inserted by
deletion.

\subsection{A prescribed law that fails to extend}\label{sec:example}

\begin{proposition}\label{prop:eight-edges}
Take the five spokes $d_i=\{c,i\}$ for $1\le i\le5$, the triples
$a=\{1,2,3\}$ and $b=\{4,5,v\}$, and the $4$-edge
$f=\{v,6,7,8\}$, using distinct vertex labels. For $0<u\le1/5$
give $a,b$ mass $1-u$ and the other edges mass $u$. The greatest
$\rho$ for which a matching law has marginals $\rho y_e$ for
every edge is $7/(3+11u)$. The larger-edge law with probability
$3(1-u)/7$ on $\{a,b\}$, $4u/13$ on $\{f\}$ and the remaining
probability on the empty matching extends to the exact
marginals if and only if $u\le12/61$.

Among hypergraphs of rank at most four with all three sizes
$2,3,4$ present and a pair graph consisting of stars, eight
edges is the minimum for failure to extend a prescribed
exact larger-edge law.
\end{proposition}

\begin{proof}
Feasibility follows from vertex loads $5u$ at $c$, $1$ at each leaf and at $v$, and $u$
elsewhere on $f$. Under the designated law every spoke is blocked on $\{a,b\}$, and all
are available on the other outcomes. The free mass minus the sum of spoke demands is
$(12-61u)/21$. A nonnegative difference allows disjoint allocations of the free mass,
proving the cutoff.

For the optimal law, consider four successive pairwise intersecting
families and their respective sums of $y_e$.
\[
\begin{array}{c|c}
 \text{clique} & \text{sum of }y_e\\ \hline
 \{a,d_1,d_2,d_3\} & 3(1-u)/7+2u\\
 \{d_1,\ldots,d_5\} & 10u/3\\
 \{b,d_4,d_5\} & 3(1-u)/7+4u/3\\
 \{b,f\} & 3(1-u)/7+4u/13
\end{array}
\]
The first sum is largest on $[0,1/5]$ by comparison at both
endpoints, and bounds $\rho$ above by $7/(3+11u)$. Each edge
appears in consecutive positions in the sequence of cliques.
Two edges conflict exactly when their sets of positions meet.
This is the interval graph instance of the clique description of
Chv\'atal~\cite{Chvatal}. At equality put a law on each clique with singleton
probabilities $\rho y_e$ and the rest empty. Draw the first clique, then sample each
next clique conditioned on its already sampled intersection. Each intersection law is
determined by the same singleton probabilities in both cliques. Contiguity ensures that
all edge choices agree, and every conflicting pair appears in a clique. The union is a
matching with the required marginals. Independent thinning by $1/\rho$ gives exact
marginals.

With at most seven edges \emph{and all three sizes $2,3,4$ present}, either there are at
most four spokes in each star or there is at most one triple overall. Both cases satisfy
the four-leaf extension test above. This proves minimality with all three sizes.

\end{proof}

\begin{remark}
Deleting $f$ and moving its sampling probability to the empty
matching preserves the availability of every spoke. This gives the
same obstruction to extending a given law with seven edges in
rank three.
\end{remark}

More generally, if the conflict graph of a hypergraph is perfect,
the intersecting-family case of F\"uredi, Kahn and Seymour~\cite{FKS}
gives $\sum_{e\in K} y_e\le1$ on each clique $K$. Indeed, take
weights $w_e=h_{|e|}$ on the intersecting family $K$. A matching
has scaled weight at most one, and the restricted fractional
matching has weight $\sum_{e\in K}y_e$. Chv\'atal's description
then places $y$ in the matching polytope.

\appendix
\section{The vertex calculation}\label{app:vertex}

For each $0\le m\le5,\ 0\le n,l\le3$, take the simplex of nonnegative $T,Y,Z$ summing to
one, setting absent masses to zero. For $1\le m\le4$, intersect it with $P\ge1-p+pT/m$,
obtained by averaging the endpoint bound. These ranges suffice. At fixed totals the
increment from $n$ to $n+1$ is $(1-2qC_3Y^2/[n(n+1)])/3$, nonnegative for $n\ge3$. The
$l$-increment is $(1-3rC_4Z^2/[l(l+1)])/4$, nonnegative for $l\ge3$. For $m\ge5$ its
increment is at least $1/2-u/6+\lambda-\xi>0$. Increasing any already positive count
leaves its mass domain unchanged in these tails.

For $m=1$ split at $T=c$. For $m=3,4$ let $b=1,3$, respectively. Use $R_m=0$ on $K\le0$,
$R_m=-bK$ on $K\ge0,\ bK\le dT$, and $R_m=-dT$ on $bK\ge dT$. Boundaries can be included
in both pieces. On each closed piece minimize the quadratic $F$ over its vertices, its
edge stationary points, and any interior stationary point with positive definite
Hessian. A singular positive semidefinite Hessian at an interior minimum gives a
constant direction to the boundary. The 91 nonempty count domains give 133 pieces. Their
smallest excess is $202104780363491468297083/135996951278657381250000000000>10^{-6}$.

To reproduce the minimum, obtain the rational vertices by intersecting pairs of boundary
lines. On each segment joining two vertices, test both endpoints and any interior
stationary point with positive quadratic coefficient. Testing all such segments includes
all boundary segments. Also solve the two derivative equations whenever their system is
nonsingular, retaining the solution when it lies in the piece. Every candidate is
feasible, including any stationary saddle.

\section{The two-size calculation}\label{app:transfer}

For each $(k,\ell)$ in the table, use the indicated
$\lambda$ in \eqref{eq:two-size-sum}. Enumerate the nondecreasing
positive integer tuples $P$ with $m(P)\le\ell$ and
$1\le n(P)\le\lfloor\ell/(kt)\rfloor$. For each total, successively
choose each part from the previous part up to the remaining total,
starting at one, and record the tuple when the remaining total is
zero. Reject a tuple that would need more than $\ell$ parts.
For $C(P)>0$, compute $U(P)$ by taking the indicated minimum over
the affine bounds at each part. For each eligible $j$ and
$1\le d\le\lfloor(1-L)/T\rfloor$, compute the two sides of the
tests preceding and in \eqref{eq:capacity-test}. All tests are
rational.
\[
\begin{array}{ccrcc}
(k,\ell)&\lambda&\#\text{ patterns}&P\text{ with }B(P)>0
  &\max\text{ left side of }\eqref{eq:capacity-test}\\ \hline
(2,3)&0&10&\varnothing&\text{--}\\
(3,4)&0&70&(2)&1738/2009\\
(3,5)&1/8&41&(2)&708/725\\
(4,5)&0&508&(1),\ (1,1),\ (2),\ (3)&34428/36335
\end{array}
\]
The numbers of vertex-capacity tests in the four rows are $0,1,2,6$,
respectively. In every test $\ell dD<1$.
\section{The 26-edge bound}\label{app:support}

\subsection{Counting the support}\label{app:counts}

Use $g=h$, $C=21/2$, and the constants $a,b_0,c,m_4$ of Section~\ref{sec:quadratic}. By
the preceding rounding proof, at an edge-minimum failure every pair component has a
vertex of degree at least five, and any odd unicyclic pair component has at least ten
edges. Each tree has at least five edges. With two or more pair components, their total
surplus in \eqref{eq:quadratic} is at least $5a+(4a-b_0-c)>16m_4$ if a tree occurs. If
all are odd unicyclic it is at least $2(4a-b_0-c)>10m_4$. There is a triple by
Section~\ref{sec:bridge}. Consequently such a failure has at least $10+17+1=28$ edges in
the first case and $20+11+1=32$ in the second. Section~\ref{sec:two-sizes}
covers an empty pair graph.

Assume one pair component. Let $n_2,n_3,n_4$ be the three edge counts. Let $t$ be one
for a tree and zero for a cycle component, let $l,d,b$ count leaves, degree-two vertices
and branches, and let $m$ be its maximum degree. There are no singletons. The following
two lower bounds both apply to the contribution of the component's $Q_2$ terms and
allocated $Q_3$ shares in \eqref{eq:quadratic}.

\paragraph{Incidence bound.}
Each leaf meets a triple, as does every degree-two vertex. The bridge from
Section~\ref{sec:bridge} has a triple using at least one vertex outside the pair graph.
If $s$ leaves meet exactly one triple, then $s\ge \max(0,2l+d+1-3n_3)$ and
$l+d+1\le3n_3$. By \eqref{eq:bridge-mass},
every triple of mass $w$ satisfies $w<1/3+(5/6)(1-w)$, hence $w<7/11$. A leaf meeting a
unique triple therefore has mass $z<1/6$ by $Y>(7+84z)/33$ from
Section~\ref{sec:quadratic}. Since $Q_2$ decreases on $[0,2/9]$, this leaf and its share
contribute at least $5/18$. Using the groups and single edges of
Section~\ref{sec:quadratic} gives the lower bound
\[
B_{\mathrm{inc}}=al-b_0d-cj+(5/18-a)\max(0,2l+d+1-3n_3),\qquad j=b-t-d.
\]

\paragraph{Degree bound.}
At a vertex of degree $m$, its $m$ incident masses sum to at most one. Jensen's
inequality for the convex $Q_2$, decreasing on $[0,1/m]$, gives a sum of at least
$mQ_2(1/m)=m-11/2+7/m$ on those edges. Each remaining pair contributes at least $-c$,
and a leaf edge outside that vertex together with its $Q_3$ share contributes at least
$a$. Take $k=0$ for a star. Otherwise there are at least $l-m+1$ leaf edges outside that
vertex because it has a nonleaf neighbor. In a nonstar tree, the two ends of its nonleaf
subtree each have at least three leaf neighbors by Section~\ref{sec:pair-structure},
giving at least three leaf edges outside the vertex. In an odd unicyclic component, at
least two cycle vertices have an off-cycle tree and each tree supplies a leaf with a
distinct parent. At least one leaf edge is therefore outside the vertex. Set
$k=\max(3,l-m+1)$ for a nonstar tree and $k=\max(1,l-m+1)$ for an odd unicyclic
component. This gives the second lower bound
\[
B_{\mathrm{deg}}=m-11/2+7/m-(n_2-m)c+k(a+c).
\]

By \eqref{eq:quadratic}, since $Q_4\ge-m_4$ and unallocated shares and $CD$ are
nonnegative, a failure needs $n_4>\max(B_{\mathrm{inc}},B_{\mathrm{deg}})/m_4$. Here is
the complete finite count test. Loop over $t\in\{0,1\}$ and all integers $4\le l\le25,\
0\le d\le25,\ 1\le b\le25,\ 2\le n_3\le25$, since at least one edge has size four and a
connected component here has at most as many leaves, degree-two vertices, or branches as
it has edges. Set $n_2=l+d+b-t,\ j=b-t-d,\ E_0=l-b-2t$. Require $n_2+n_3\le25,\
j\ge1-t,\ E_0\ge2,\ l+d+1\le3n_3$. For $t=0$ require $b\ge2,\ n_2\ge10$. For a tree with
$b=1$, require $d=0,\ l\ge5,\ n_3\ge4$, the last condition by
Section~\ref{sec:three-triples}. For a tree with $b\ge2$, require $l\ge7$: its two
nonleaf subtree ends have degree at least four and some vertex has degree at least five,
so $E_0\ge3$ and $l=b+2+E_0\ge7$. Loop through $5\le m\le E_0+3$, requiring $m=l$ in the
star case. These are necessary degree and count conditions by
Section~\ref{sec:pair-structure} and Lemma~\ref{lem:residual}. The lower bound $n_3\ge2$
follows from $l+d+1\le3n_3$.

For each retained tuple enumerate the integers
\[
\max\bigl(1,1+\lfloor\max(B_{\mathrm{inc}},B_{\mathrm{deg}})/m_4\rfloor\bigr)
 \le n_4\le26-n_2-n_3 .
\]
The displayed ranges give $6350$ degree rows before restricting $n_4$. The only
remaining count triples $(n_2,n_3,n_4)$ are
\[
(5,4,15),\ (5,4,16),\ (5,4,17),\ (5,5,15),\ (5,5,16),\ (5,6,15),\ (10,4,12).
\]
The first six have a five-leaf star. The last has $(t,l,d,b,m)=(0,5,2,3,5)$.

\subsection{Five-leaf stars with fifteen quadruples}\label{sec:fifteen-quadruples}

Consider the remaining star cases with fifteen $4$-edges. Jensen's bound on the
spoke sum is $5Q_2(1/5)=9/10>14m_4$. Thus all fifteen $4$-edges must have negative $Q_4$ by
\eqref{eq:quadratic}, and each has mass greater than $1/4$. If such an edge contains a
leaf of spoke mass $z$, the leaf bound $Y>(7+84z)/33$ and capacity $z+Y+1/4<1$ imply
$z<71/468$. If there are two such leaves, the total spoke mass is at most
$2(71/468)+3(2/9)=227/234$, and Jensen then gives $5Q_2((227/234)/5)>15m_4$. There is
therefore at most one leaf meeting a 4-edge.

For a fixed leaf mass $z\in[0,2/9]$, Jensen on the other four spokes gives the lower bound
\[
Q_2(z)+4Q_2((1-z)/4)=9/10+(35/4)(z-1/5)^2.
\]
Here their average is at most $(1-z)/4$ and $Q_2$ decreases on $[0,1/4]$. If three
triples meet this leaf, their masses $w_i$ sum to at most $1-z$. By the sum-of-squares
bound, their $Q_3$ terms sum to at least $(3-3\sum_i w_i)^2/3\ge3z^2$. Adding this to
the spoke lower bound gives at least its quadratic minimum $93/94>15m_4$. So at most two
triples meet each leaf.

At every leaf avoiding 4-edges, irreducibility gives $qY>1-p=1/3$. Since one triple has
mass below $7/11<7/9$, that leaf meets exactly two triples whose masses sum to more than
$7/9$. There are at least four such leaves. They cannot all have the same pair of
triples, since a triple contains at most three leaves. Two distinct pairs thus impose
two inequalities $\delta_i+\delta_j>1/3$ with $\delta_i=3x_i-1$ for triple $i$. Add them
and apply Cauchy--Schwarz. The squared norm of the coefficient vector is at most six,
since the pairs overlap in at most one triple. The sum of all $Q_3(x_i)=\delta_i^2$ is
therefore at least $2/27$. Together with $9/10$ on the spokes this exceeds $15m_4$,
contradicting \eqref{eq:quadratic}. This excludes the three star cases with fifteen
4-edges.

\subsection{Five-leaf stars with sixteen or seventeen quadruples}\label{sec:negative-mass}

Treat the remaining star cases $(n_3,n_4)=(4,16),(4,17),(5,16)$. Let $A=\{f:|f|=4,\
Q_4(x_f)<0\}$, $N=|A|$, and $W=\sum_{f\in A}x_f$. By the spoke bound $9/10>14m_4$ and
\eqref{eq:quadratic}, $15\le N\le n_4$. Every $f\in A$ has $x_f>1/4$. Write $z_v$ for
the spoke mass at leaf $v$, $T=\sum_v z_v$, and $j$ for the number of leaves on edges of
$A$. If $T\le3/4$, Jensen's inequality gives a spoke sum at least $5Q_2(3/20)>17m_4$,
contrary to \eqref{eq:quadratic}. Hence the star center belongs to no edge of $A$. At
each leaf touched by $A$, $z_v<\lambda=71/468$ by the capacity calculation above. For
$j\ge3$, $T\le3\lambda+4/9$ and $5Q_2(T/5)>17m_4$. Hence $j\le2$.

Define the lower bound on the spoke sum by
\[
B_j=jQ_2(\lambda)+(5-j)Q_2\!\left(\min\!\left(\frac29,\frac{1-j\lambda}{5-j}\right)\right).
\]
For $j=0$ use Jensen and $T\le1$. For $j=1$ use the fixed-leaf square above, which is
decreasing for $z_v<\lambda<1/5$. For $j=2$ the displayed minimum is $2/9$ and each mass
has its stated upper bound. Here $Q_2$ decreases up to $2/9$. Set $a_4=126/13$ and
$z_0=167/504$. Completing the square gives $Q_4(z)=a_4(z-z_0)^2-m_4$. Equation
\eqref{eq:quadratic} and Cauchy--Schwarz imply
\[
W > Nz_0-\sqrt{N(Nm_4-B_j)/a_4}
\]
when $Nm_4>B_j$. If $Nm_4\le B_j$, \eqref{eq:quadratic} directly excludes the row.

For the other bound on $W$, sum \eqref{eq:bridge-mass} over $f\in A$. If a vertex $v$
lies in $i\ge1$ edges of $A$, then $i\le3$. At a touched leaf, $X_3(v)>(7+84z_v)/33$
together with $X_3(v)+z_v+i/4<1$ gives $i z_v<i(26-33i/4)/117\le19/117$. Also $i
X_3(v)\le i(1-i/4)\le1$. The center has no incidence in $A$. At an outside vertex (a
vertex other than the star leaves) with $i\ge1$, attribute $iX_3(v)$ to the contributing
triples one incidence at a time. If $i=3$, capacity gives $i x_g\le3/4$ for each such
triple $g$. If $i\le2$ and $g$ avoids the center, then $H_2(g)\le4/9$ from the other two
vertices and $H_4(g)>1/4$. Hence \eqref{eq:bridge-mass} gives $x_g<37/81-11/312$. A
triple through the center has mass less than $1/4$ by $T>3/4$. Thus in all cases $i
x_g\le\beta=2(37/81-11/312)>3/4$.

With four triples there are at most $3\cdot4-9=3$ outside incidences by
Section~\ref{sec:three-triples}'s leaf count. With five triples and $n_4\le16$, there
are at most six outside incidences by the same count, and at most $5+j$ by the following
refinement. A leaf untouched by $A$ meets at most one 4-edge because at most one 4-edge
is outside $A$. If that edge has $x_f\ge26/63$, the leaf bound gives
$z_v<(26-33(26/63))/117$. The fixed-leaf square above then exceeds $15m_4$,
contradicting \eqref{eq:quadratic}, since in this case $N=15$. Any remaining 4-edge at
such a leaf has mass at most $1/4$, the lower root of $Q_4$. A unique triple there would
have mass less than $14/27$ by Section~\ref{sec:three-triples}, and
$(3/7)(14/27)+(4/13)/4<1/3$, contrary to the leaf bound. Every untouched leaf thus has
at least two triple incidences and every touched leaf has at least one. The outside
count is at most $15-2(5-j)-j=5+j$.

Put $I=3$ for four triples and $I=\min(6,5+j)$ for five. Summing \eqref{eq:bridge-mass}
with the bounds just proved gives
\[
W<U=\frac N4+\frac7{18}\frac{19j}{117}+\frac{11}{84}(j+\beta I).
\]
For each $(n_3,n_4)$ in this case, each integer $15\le N\le n_4$, and $j=0,1,2$, the
finite calculation gives either $Nm_4\le B_j$ or both $Nz_0-U>0$ and
$a_4(Nz_0-U)^2>N(Nm_4-B_j)$. The latter contradicts the lower bound on $W$. This
excludes all remaining star cases.

\subsection{The ten-pair cycle component}\label{sec:ten-pairs}

For $(n_2,n_3,n_4)=(10,4,12)$, the pair degrees are five leaves, two degree-two
vertices, and three branch vertices of degrees $5,3,3$, by the degree sum. Let $v$ be
the degree-five vertex and remove the five leaves from the pair graph. The resulting
connected graph is unicyclic on five vertices. If it has no degree-one vertex, it is a
5-cycle and $v$ has three direct leaf neighbors in the original graph. Both degree-three
vertices have one direct leaf each. If $v$ is adjacent on the cycle to either
degree-three vertex, that vertex has pair load $>3/5$ by its leaf inequality. Otherwise
the cycle order is $v,u,w,b,u'$, where $u,u'$ have degree two and $w,b$ have degree
three. Let $A_1,A_2$ be the masses from $v$ to $u,u'$ and $D_1,D_2$ the masses from
these neighbors to $w,b$, respectively. Let $H$ be the mass on $wb$. Adding the three
leaf inequalities at $v$ gives $A_1+A_2>1-2T_v/3\ge1/3$. The leaf inequalities at $w,b$
give
\[
T_w<(9(D_1+H)-3)/4,\qquad T_b<(9(D_2+H)-3)/4.
\]
Substitute into $5(T_w+T_b)-14H>3$ for $wb$ to obtain $45(D_1+D_2)+34H>42$. Since
$H<1/2$, $D_1+D_2>5/9$. Hence one of $u,u'$ has pair load greater than $4/9$. In either
5-cycle case, $v$ has a neighbor of load at least $16/45$. Apply $R_{4,16/45}(1,z)<1$
and use the degree-four bound at all other vertices. Residual rounding then contradicts
edge-minimal failure.

If the graph on five nonleaves has a degree-one vertex, it must be $v$. Indeed each of
its degree-one vertices needs at least three original leaf neighbors by the branch
calculation in Section~\ref{sec:pair-structure}. To have degree five, $v$ then has four
leaf neighbors, leaving one leaf elsewhere. The only possible odd cycle now has length
three, and the two other vertices $u,v$ form a path from a cycle vertex to $v$. The
intermediate vertex $u$ has degree two: the cycle needs at least two branch vertices,
and $v$ uses the other branch degree. Write $A_1=x_{vu}$ and $D_1$ for the mass of the
other edge at $u$. If $T_u\ge16/45$, the same residual bound at $v$ applies. If
$T_u<16/45$, adding the four leaf inequalities at $v$ gives $A_1>(12-11T_v)/9\ge1/9$, so
$D_1<11/45<2/7$. Its $Q_2$ is positive. The edge of mass $D_1$ is internal and outside
$v$, so in $B_{\mathrm{deg}}=8171/11340$ it was counted only by the lower bound $-c$.
Replacing that bound by zero gives $B_{\mathrm{deg}}+c>12m_4$, contradicting
\eqref{eq:quadratic}. This excludes the last count triple and proves the cutoff at 26
positive edges.

\section*{Data and code availability}
This preprint presents a theoretical mathematical proof; no external empirical datasets were generated or analyzed.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}